\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\SNR}{\mathrm{SNR}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}

\title{The Memory Envelope of Complex Synapses}
\hypersetup{pdftitle={The Memory Envelope of Complex Synapses},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A synapse with $M$ internal states and a weak or strong weight is changed at random by potentiation and depression events that arrive at rate $r$. A memory stored in $N$ such synapses at time $0$ is overwritten by later events. The known upper bound on its signal-to-noise ratio $\SNR(t)$, over all such synapses, is $\sqrt N e^{-rt/(M-1)}$ up to time $(M-1)/r$ and $\sqrt N(M-1)/(e\,rt)$ later. Whether it is tight at times below order $M/r$ was stated as an open question. We measure $t$ in units of $1/r$ and prove:
\begin{itemize}[leftmargin=1.5em]
\item If potentiation and depression are equally likely, the maximum of $\SNR(t)$ is $\sqrt N e^{-t}$ for every number $M\ge2$ of states and all $t\le\ln2$. Two states reach it. For every $t>\ln2$ some synapse with finitely many states exceeds this value.
\item Over all potentiation probabilities the maximum is $\sqrt N e^{-t}$ for every $M\ge2$ and all $t\le\ln(27/16)$. With three or more states it is larger for all $t>11/16$.
\item For any number of states, $\SNR(t)\le\sqrt N\,(e^{-2t}I_0(2t))^{1/2}$, which decays like $t^{-1/4}$. For $M\ge6$ this is below the known bound for all $0<t\le M-1$.
\item For $M$ states, $\SNR(t)\le\sqrt N\,(2\ln M/t)^{1/2}$. So a memory has $\SNR(t)\ge1$ at most until time $2N\ln M$.
\item For every fixed $\varepsilon>0$, all sufficiently large $t$ and all $M\ge t^{1/2+\varepsilon}$, the maximum of $\SNR(t)/\sqrt N$ is $\min((\ln M/t)^{1/2},t^{-1/4})$ up to constant factors that depend only on $\varepsilon$.
\end{itemize}
The two bounds at early times and the bound for $M$ states are also proved in Lean~4.
\end{abstract}

\section{Introduction}

Synapses store memories in their strengths, and new memories overwrite old ones. If a synapse has only two strengths and no further internal state, a memory is lost exponentially fast. Models of complex synapses therefore add internal states: an event may change the internal state and leave the strength as it is. In~\cite{LG} the question was asked how much this can help at best. A synapse there is a Markov chain on $M$ states. Each state has a weak ($-1$) or strong ($+1$) weight. Potentiation and depression events arrive at rate $r$, and each event moves the state with one of two fixed transition matrices. A memory is stored at time $0$ in $N$ synapses, and $\SNR(t)$ measures how well an ideal observer of the weights can still recognize it at time $t$.

The main result of~\cite{LG} is an envelope that no synapse with $M$ states can exceed,
\begin{equation}\label{env}
\frac{\SNR(t)}{\sqrt N}\le E_M(rt),\qquad E_M(t)=\begin{cases}e^{-t/(M-1)}, & t\le M-1,\\ (M-1)/(e\,t), & t\ge M-1.\end{cases}
\end{equation}
It is described there as tight at late times, longer than $O(M/r)$, where models come close to it. The tightness at earlier times was stated as an open question, with the expectation that a further constraint is at work.

This paper gives such a constraint. The weight at time $t$ is a random function of the signs of the past events, and $\SNR(t)/\sqrt N$ is its covariance with a weighted sum of these signs, in which the event of age $k$ has the Poisson weight $c_k=e^{-t}t^k/k!$ (time in units of $1/r$). Since the weight lies in $[-1,1]$, the covariance is at most the mean absolute value of the centred sum (Theorem~\ref{sup}). This bound holds for every number of states and is the supremum over all finite synapses. For balanced events and $t\le\ln2$ the newest event decides the sign of the sum, and the bound is exactly $e^{-t}$. For a given number $M$ of states a second constraint applies: what the state knows about an event cannot grow while further events arrive, and the state holds at most $\ln M$ nats about all events together. So it holds at most $\ln M/(k+1)$ about the event of age $k$. Table~\ref{tab} lists the bounds.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.33\textwidth}>{\raggedright}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Range of $t$ (in units of $1/r$) & Previous best bound~\cite{LG} & This paper\\
\midrule
$t\le\ln 2$, balanced events & $e^{-t/(M-1)}$ & $e^{-t}$, attained for every $M\ge2$ (\mbox{Theorem~\ref{early}})\\
$t\le\ln(27/16)$, any balance & $e^{-t/(M-1)}$ & $e^{-t}$, attained for every $M\ge2$ (\mbox{Theorems~\ref{early}}, \ref{any})\\
$0<t\le M-1$, $M\ge6$ & $e^{-t/(M-1)}$ & $(e^{-2t}I_0(2t))^{1/2}\sim(4\pi t)^{-1/4}$ (Theorem~\ref{all})\\
$M-1\le t<\frac{(M-1)^2}{2e^2\ln M}$, $M\ge62$ & $(M-1)/(e\,t)$ & $(2\ln M/t)^{1/2}$ (Theorem~\ref{states})\\
\bottomrule
\end{tabular}
\caption{Upper bounds on $\SNR(t)/\sqrt N$ for synapses with $M$ states. The last two bounds of this paper hold for all $t>0$ and $M\ge2$. In the ranges given they are below the envelope of~\cite{LG}.}
\label{tab}
\end{table}

By Corollary~\ref{order}, the smaller of the last two bounds of the table has the right order for all large $t$ and $M\ge t^{1/2+\varepsilon}$, up to constant factors that depend on $\varepsilon$. By Corollary~\ref{life} and the remark after it, the envelope~\eqref{env} is not tight up to a constant factor at any times $t=t(M)$ that tend to infinity with $M$ and are $o(M^2/\ln M)$. The bounds do not contradict~\cite{LG}: for large $M$, tightness up to a constant factor is possible from times of order at least $M^2/\ln M$ on.

\paragraph{Lifetime.} If the lifetime of a memory is the last time with $\SNR(t)\ge1$, it is at most $2N\ln M$ in units of $1/r$ (Corollary~\ref{life}). The envelope~\eqref{env} gives $\sqrt N(M-1)/e$ (if this is at least $M-1$), so the linear growth in $M$ there can continue only up to $M$ of order $\sqrt N\ln N$.

\paragraph{Related work.} For models in which the weight is a linear superposition of past events it is shown in~\cite{BF} that $t^{-1/2}$ is the slowest power-law decay with bounded weights. The bounds here hold for every synapse of the model of~\cite{LG} with $M$ states. Memory lifetimes of particular models of complex synapses are studied in~\cite{E17,E22}, and the recall of memories from such synapses in~\cite{SDL}. To our knowledge the bounds of this paper are new.

\paragraph{Scope.} As in~\cite{LG}, the noise term is $\sqrt N$, without the correction for unbalanced events. For balanced events, or weights that are $0$ on average, there is no correction. For balanced events, the exact maximum for a given $M\ge3$ and $t>\ln2$ is not determined here. The exact time up to which $e^{-t}$ is the maximum over all balances and all finite synapses is not determined either. It lies between $\ln(27/16)=0.523\ldots$ and $11/16$.

\section{Model and the bound for every number of states}

A synapse has a finite set of states with weights $w_i\in[-1,1]$ ($w_i=\pm1$ in~\cite{LG}). An event is a potentiation ($s=+1$) with probability $p$ and a depression ($s=-1$) with probability $q=1-p$, independently of all others, where $0<p<1$. It moves the state with the stochastic matrix $P$ or $D$, respectively. Put $T=pP+qD$, let $\pi$ be a stationary distribution of $T$, and let $w$ be the column vector of the weights. The memory curve of~\cite[equation (3)]{LG} is
\[
\SNR(t)=\sqrt N\,S(t),\qquad S(t)=2pq\;\pi(P-D)\,e^{rt(T-I)}\,w .
\]
From now on $r=1$. Put $c_k=e^{-t}t^k/k!$ for $k\ge0$, so that $\sum_kc_k=1$, and $\mu=p-q$.

\begin{theorem}\label{sup}
Let $s_0,s_1,\dots$ be independent, $+1$ with probability $p$ and $-1$ with probability $q$. For every synapse, with any number of states, and all $t\ge0$,
\[
S(t)\le B(t,p):=\E\Bigl|\sum_{k\ge0}c_k(s_k-\mu)\Bigr| .
\]
For all $t$ and $p$, $B(t,p)$ is the supremum of $S(t)$ over all synapses with finitely many states and weights $\pm1$.
\end{theorem}

\begin{proof}
Let $X_0$ have distribution $\pi$, let an event with sign $s$ move $X_0$ to $X_1$, and let further independent events lead to $X_2,X_3,\dots$. All $X_k$ have distribution $\pi$. With $x=\pi PT^kw$ and $y=\pi DT^kw$ we have $\E[s\,w(X_{k+1})]=px-qy$ and $\E w(X_{k+1})=px+qy$. So
\begin{equation}\label{ak}
\Cov(s,w(X_{k+1}))=px-qy-(p-q)(px+qy)=2pq(x-y)=2pq\,\pi(P-D)T^kw=:a_k .
\end{equation}
Since $e^{t(T-I)}=\sum_kc_kT^k$, we get $S(t)=\sum_kc_ka_k$.

Fix $n$ and run the stationary chain for $n+1$ events, with signs $s_n,\dots,s_1,s_0$ in the order of time ($s_0$ is the last one) and final state $Z$. By stationarity $\Cov(s_k,w(Z))=a_k$ for $k\le n$. Hence
\[
\sum_{k\le n}c_ka_k=\E\Bigl[w(Z)\sum_{k\le n}c_k(s_k-\mu)\Bigr]\le\E\Bigl|\sum_{k\le n}c_k(s_k-\mu)\Bigr| ,
\]
because $|w|\le1$. Let $n\to\infty$.

For the second statement let the state be the string of the signs of the last $n$ events, so there are $2^n$ states, and let the weight be the sign of $Y_n=\sum_{k<n}c_k(s_k-\mu)$, with $+1$ if $Y_n=0$. The stationary distribution is the product distribution. Then $a_k=0$ for $k\ge n$, and $S(t)=\E|Y_n|$, which tends to $B(t,p)$ for $n\to\infty$.
\end{proof}

\section{Early times}

\begin{theorem}[balanced events]\label{early}
Let $p=1/2$. For $0\le t\le\ln2$, $S(t)\le e^{-t}$ for every synapse, and for every $M\ge2$ a synapse with $M$ states attains equality. For every $t>\ln2$ there is a synapse with finitely many states and $S(t)>e^{-t}$.
\end{theorem}

\begin{proof}
Here $\mu=0$, $c_0=e^{-t}$ and $\sum_{k\ge1}c_k=1-c_0$. Let $R=\sum_{k\ge1}c_ks_k$, so $|R|\le1-c_0$. If $c_0\ge1/2$, then $|R|\le c_0$, so $s_0(c_0s_0+R)\ge0$ and $|c_0s_0+R|=c_0+s_0R$. The expectation is $c_0$, since $s_0$ and $R$ are independent and $\E R=0$. So $B(t,1/2)=e^{-t}$, and Theorem~\ref{sup} gives the bound. For equality let every potentiation lead to state $2$ and every depression to state $1$, with weights $1$ in state $2$ and $-1$ in state $1$. Then $a_0=\Var(s_0)=1$ and $a_k=0$ for $k\ge1$, so $S(t)=e^{-t}$. All other states have stationary probability $0$.

If $c_0<1/2$, then $|c_0s_0+R|\ge c_0+s_0R$ always, and the inequality is strict with positive probability: if $s_0=1$ and $s_k=-1$ for $1\le k\le K$ with $K$ large, then $c_0+R<0$. So $B(t,1/2)>e^{-t}$, and the second part of Theorem~\ref{sup} gives the synapse.
\end{proof}

\begin{theorem}[any balance]\label{any}
For every $p$ and $0\le t\le\ln(27/16)$, $S(t)\le e^{-t}$ for every synapse. For $p=1/2$ and every $M\ge2$ equality is attained by Theorem~\ref{early}. For $p=2/3$ there is a synapse with three states and $S(t)=\frac{16}{27}(1+t)e^{-t}$, which exceeds $e^{-t}$ for every $t>11/16$.
\end{theorem}

\begin{proof}
By symmetry (exchange the two signs) let $q\le1/2$. Put $\sigma=1-c_0$. Since $c_0\ge16/27>1/2$, we have $\sigma<1/2$. Let $\eta_k=1$ if $s_k=-1$ and $\eta_k=0$ otherwise, so $s_k-\mu=2(q-\eta_k)$. Let $V=\sum_{k\ge1}c_k\eta_k$, which lies in $[0,\sigma]$ and has mean $q\sigma$. The sum in Theorem~\ref{sup} is $Y=2(q-c_0\eta_0-V)$, as $\sum_kc_k=1$. Its mean is $0$, so
\[
B(t,p)=\E|Y|=2\E Y^+=4\E(q-c_0\eta_0-V)^+ .
\]
If $\eta_0=1$, then $q-c_0-V\le1/2-c_0<0$. If $\eta_0=0$, which has probability $p$ and is independent of $V$, then
\[
\E(q-V)^+=q-q\sigma+\E(V-q)^+ .
\]
If $q\ge\sigma$, the last term is $0$ and $B=4pq\,c_0\le c_0$. If $q<\sigma$, convexity on $[0,\sigma]$ gives $(V-q)^+\le(V/\sigma)(\sigma-q)$, and the right side has mean $q(\sigma-q)$. Then $B\le4pq(1-\sigma+\sigma-q)=4p^2q\le16/27\le e^{-t}$.

For the second part, let a potentiation move state $1$ to $2$, $2$ to $3$ and $3$ to $3$, let a depression move every state to $1$, and let the weights be $(-1,-1,1)$. The weight is $2(1-\eta_0)(1-\eta_1)-1$, since the state is $3$ exactly if the last two events were potentiations. So $a_0=a_1=\Cov(s_0,2(1-\eta_0)(1-\eta_1))=4p^2q=16/27$, and $a_k=0$ for $k\ge2$.
\end{proof}

For $p=2/3$ the synapse with three states shows that unbalanced events can help before $\ln2=0.693\ldots$, as $11/16=0.6875$.

\section{All times}

\begin{theorem}\label{all}
For every synapse and every $t\ge0$,
\[
S(t)\le\Bigl(4pq\sum_kc_k^2\Bigr)^{1/2}\le\beta(t):=\bigl(e^{-2t}I_0(2t)\bigr)^{1/2},
\]
with the modified Bessel function $I_0$, and $\beta(t)=(1+o(1))(4\pi t)^{-1/4}$ for $t\to\infty$. For $p=1/2$, the supremum of $S(t)$ over all synapses is $(1+o(1))(2/\pi)^{1/2}(4\pi t)^{-1/4}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{sup} and the Cauchy-Schwarz inequality, $S(t)^2\le\Var(\sum_kc_ks_k)=4pq\sum_kc_k^2$, and $\sum_kt^{2k}/(k!)^2=I_0(2t)$. Since $I_0(x)=(1+o(1))e^x(2\pi x)^{-1/2}$, the second statement follows. For $p=1/2$, $\max_kc_k=O(t^{-1/2})$ is $o((\sum_kc_k^2)^{1/2})$, so the normalized sum converges in distribution to a standard normal variable by the central limit theorem (Lindeberg's condition holds, since the terms are bounded by $\max_kc_k$). Its second moments are $1$, so the first absolute moments converge to $(2/\pi)^{1/2}$. By Theorem~\ref{sup} this is the supremum.
\end{proof}

\begin{corollary}\label{compare}
For every $M\ge6$, $\beta(t)<E_M(t)$ for all $0<t\le M-1$. For every $\varepsilon>0$ and all sufficiently large $M$, $\beta(t)<E_M(t)$ for all $0<t\le(1-\varepsilon)(4\pi)^{1/3}e^{-4/3}M^{4/3}$.
\end{corollary}

\begin{proof}
Since $I_0(2t)=\frac1\pi\int_0^\pi e^{2t\cos\theta}\,d\theta$, $\beta(t)^2$ is the average of $e^{-2t(1-\cos\theta)}$ over $\theta$. So $\ln\beta$ is strictly convex, with $\ln\beta(0)=0$, and $\beta$ is strictly decreasing. A strictly convex function that is $0$ at $0$ and less than $-1$ at $t=M-1$ lies strictly below the line $-t/(M-1)$ for $0<t\le M-1$. So for the first statement it suffices that $\beta(M-1)<e^{-1}$. This holds for $M=6$, as $\beta(5)=0.3575\ldots<0.3678$, and for larger $M$ by monotonicity.

For $t\ge M-1$ the inequality $\beta(t)<(M-1)/(et)$ says $t\beta(t)<(M-1)/e$. By Theorem~\ref{all}, $t\beta(t)=(1+o(1))(4\pi)^{-1/4}t^{3/4}$, uniformly in $t\ge M-1$ as $M\to\infty$, and the second statement follows.
\end{proof}

\section{A given number of states}\label{given}

\begin{theorem}\label{states}
For every synapse with $M\ge2$ states and every $t>0$,
\[
S(t)\le\Bigl(2\ln M\cdot\frac{1-e^{-t}}t\Bigr)^{1/2}\le\Bigl(\frac{2\ln M}t\Bigr)^{1/2}.
\]
More precisely, the numbers $a_k$ of~\eqref{ak} satisfy $|a_k|\le(2\ln M/(k+1))^{1/2}$ for all $k\ge0$.
\end{theorem}

\begin{proof}
Take the stationary chain of the proof of Theorem~\ref{sup}, with last events $\dots,s_1,s_0$ and final state $Z$. Let $\mathcal I_k=I(s_k;Z)$ be the mutual information in nats. By stationarity it is the information between the sign of an event and the state after this event and $k$ further ones.

(i) $\mathcal I_{k+1}\le\mathcal I_k$. Let $Z'$ be the state after an event with sign $s$ and $k$ further events, and let $Z''$ be the state one event later. The last step does not depend on $s$ given $Z'$. So $s\to Z'\to Z''$ is a Markov chain, and the data processing inequality applies.

(ii) $\sum_{j\le k}\mathcal I_j\le\ln M$. The signs $s_0,\dots,s_k$ are independent, so $\sum_{j\le k}I(s_j;Z)\le I(s_0,\dots,s_k;Z)\le H(Z)\le\ln M$.

By (i) and (ii), $\mathcal I_k\le\ln M/(k+1)$. Next, $a_k=\Cov(s_k,w(Z))=\E[w(Z)(\E[s_k\mid Z]-\mu)]$, so $|a_k|\le\E|\E[s_k\mid Z]-\mu|$. This is the $L^1$ distance between the joint law of $(s_k,Z)$ and the product of its marginals, since for each value $z$ both signs contribute $|\Prob(s_k=1\mid z)-p|$. By Pinsker's inequality it is at most $(2\mathcal I_k)^{1/2}$. This proves the bound on $a_k$.

Let $K$ be a Poisson variable with mean $t$. Then $S(t)=\E a_K\le(2\ln M)^{1/2}\,\E(K+1)^{-1/2}\le(2\ln M)^{1/2}(\E\frac1{K+1})^{1/2}$ by Jensen's inequality, and $\E\frac1{K+1}=(1-e^{-t})/t$.
\end{proof}

\begin{corollary}\label{life}
\begin{enumerate}[(a)]
\item The bound $(2\ln M/t)^{1/2}$ is below $(M-1)/(et)$ for every $t<(M-1)^2/(2e^2\ln M)$. For $M\ge62$ this range contains times $t\ge M-1$, and there $S(t)$ is at most $e(2t\ln M)^{1/2}/(M-1)$ times $E_M(t)$. So for large $M$ the envelope~\eqref{env} is not tight up to a constant factor at times $M-1\le t=o(M^2/\ln M)$.
\item If $\SNR(t)\ge1$, then $t\le2N\ln M$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The first statement follows by squaring. The inequality $(M-1)^2/(2e^2\ln M)>M-1$ is equivalent to $M-1>2e^2\ln M$, which holds from $M=62$ on. The factor is the quotient of the two bounds. (b) $1\le\sqrt N(2\ln M/t)^{1/2}$.
\end{proof}

At times $t\le M-1$ that tend to infinity with $M$ the envelope is not tight up to a constant factor either, since there $\beta(t)\to0$ by Theorem~\ref{all} while $E_M(t)\ge e^{-1}$.

The remaining results are lower bounds. The first one is a random walk with reflecting ends. The second one stores samples of a shorter walk in a queue.

\begin{theorem}\label{walk}
Let $p=1/2$ and $t\ge1$. For every $M\ge2\lceil(32t)^{1/2}\rceil$ there is a synapse with $M$ states and $S(t)\ge1/(4(32t)^{1/2}+4)$.
\end{theorem}

\begin{proof}
Let $m=2\lceil(32t)^{1/2}\rceil$, so $m^2\ge128t$. The states are $1,\dots,m$. A potentiation moves $i$ to $\min(i+1,m)$, a depression to $\max(i-1,1)$, and the weight is $-1$ for $i\le m/2$ and $1$ for $i>m/2$. The uniform distribution is stationary. In the vector $\pi(P-D)$ the entry of state $m$ is $2/m$, that of state $1$ is $-2/m$, and all others are $0$. So $a_k=\frac12\cdot\frac2m(u_k(m)-u_k(1))$ with $u_k(i)=\E[w(X_k)\mid X_0=i]$, and $u_k(1)=-u_k(m)$ by symmetry. Hence $a_k=\frac2mu_k(m)$. This is nonnegative, since the walks from $m$ and from $1$ driven by the same events keep their order.

Let $k\le m^2/64$. If the walk from $m$ is at or below $m/2$ after $k$ steps, then the free walk with the same events has a range of at least $m/2$ in these steps, so its absolute value has reached $m/4$. By Kolmogorov's inequality this has probability at most $16k/m^2\le1/4$. So $u_k(m)\ge1/2$ and $a_k\ge1/m$. For a Poisson variable $K$ with mean $t$, $\Prob(K>m^2/64)\le64t/m^2\le1/2$. So $S(t)=\E a_K\ge1/(2m)\ge1/(4((32t)^{1/2}+1))$. Further states can be added with stationary probability $0$.
\end{proof}

\begin{theorem}\label{queue}
Let $p=1/2$, $t\ge16$ and $M\ge60\cdot2^{3/2}\,t^{1/2}$. There is a synapse with $M$ states and
\[
S(t)\ge\frac1{31}\left(\frac{\min\bigl(\ln\frac M{60\,t^{1/2}},\,\frac{t^{1/2}}4\bigr)}t\right)^{1/2}.
\]
\end{theorem}

\begin{proof}
\emph{Construction.} Let $b\ge1$ be an integer with $b+1\le t^{1/2}/2$. Put
\[
\Lambda=\frac t{b+1},\qquad R=4b,\qquad h=\frac R\Lambda=\frac{4b(b+1)}t,\qquad m=2\lceil4(3\Lambda+1)^{1/2}\rceil .
\]
Then $h<4(b+1)^2/t\le1$. The state is $(X,f,\xi_1,\dots,\xi_b)$ with $X\in\{1,\dots,m\}$, a phase $f\in\{0,\dots,R-1\}$ and $\xi_i=\pm1$. At an event with sign $s$, $X$ moves to $X+s$, kept in $\{1,\dots,m\}$. With probability $h$, independently of everything else, there is a tick, and $f$ becomes $f+1$ modulo $R$. If this brings $f$ back to $0$, there is a shift: $\xi_b$ takes the value of $\xi_{b-1}$, \dots, $\xi_2$ that of $\xi_1$, and $\xi_1$ becomes $v(X)$ with the new position $X$, where $v(X)=1$ for $X>m/2$ and $-1$ otherwise. The weight is $\xi_b$. The tick does not depend on the sign, so this is a pair of stochastic matrices. For the stationary law, run the machine on a two-sided sequence of independent signs and ticks, with $X$ and $f$ uniform.

\emph{Step 1.} The newest event has age $0$, and $s_k$ is the sign of the event of age $k$. Let $\tau$ be the age of the event with the $b$-th last shift. Let $A_i$ be the coefficient $a_i$ of the random walk of Theorem~\ref{walk} with $m$ states, and $A_i=0$ for $i<0$. Then $S(t)=\E A_{K-\tau}$, where $K$ is Poisson with mean $t$ and independent of $\tau$. Indeed the weight is $v(X)$ taken just after the event of age $\tau$, and the ticks and phases are independent of the signs and of $X$. Given $\tau=j$, the covariance of $s_k$ with the weight is $A_{k-j}$ for $k\ge j$. It is $0$ for $k<j$, since then the sample was taken before the event of age $k$. The conditional mean of $s_k$ is $0$, so $a_k=\E A_{k-\tau}$.

\emph{Step 2.} By the proof of Theorem~\ref{walk}, $A_i\ge0$ for all $i$ and $A_i\ge1/m$ for $0\le i\le m^2/64$, and $m^2/64\ge3\Lambda+1$.

\emph{Step 3.} $\Prob(1\le K-\tau\le3\Lambda+1)\ge1/2$. The phase $f$ is the number of ticks since the last shift, so the $b$-th last shift is the $J$-th last tick with $J=(b-1)R+f+1$. The phase $n$ events ago is uniform and independent of the ticks since then, so $f$ is uniform and independent of these ticks, for every $n$. Hence, given $f$, $\tau+1$ is a sum of $J$ independent geometric variables with mean $1/h$ and variance at most $1/h^2$. Its mean $J/h=J\Lambda/R$ lies in $[(b-1)\Lambda,b\Lambda]$. As $t=(b+1)\Lambda$, the mean of $K-\tau$ given $f$ is $t+1-J/h$ and lies in $[\Lambda+1,2\Lambda+1]$. The variance is at most $t+J/h^2\le t+bR\Lambda^2/R^2=t+\Lambda^2/4$. By Chebyshev's inequality $K-\tau$ differs from its mean by more than $\Lambda$ with probability at most $t/\Lambda^2+1/4=(b+1)^2/t+1/4\le1/2$.

\emph{Step 4.} So $S(t)\ge1/(2m)$. Since $\Lambda\ge2t^{1/2}\ge8$, we have $3\Lambda+1\le\frac{25}8\Lambda$ and $m\le8(3\Lambda+1)^{1/2}+2\le15\Lambda^{1/2}$. This gives $S(t)\ge\frac1{30}((b+1)/t)^{1/2}$, with
\[
mR\,2^b\le15\Bigl(\frac t{b+1}\Bigr)^{1/2}\cdot4b\cdot2^b\le60\,t^{1/2}\,2^{3b/2}
\]
states, where the last step uses $b(b+1)^{-1/2}\le b^{1/2}\le2^{b/2}$.

\emph{Choice of $b$.} Put $A=M/(60t^{1/2})\ge2^{3/2}$ and $b=\min(\lfloor\frac23\log_2A\rfloor,\lfloor t^{1/2}/2\rfloor-1)$. Then $b\ge1$, $b+1\le t^{1/2}/2$, and at most $M$ states are used. More states can be added with stationary probability $0$. If the first term is the minimum, $b+1\ge\frac23\log_2A\ge0.96\ln A$. If the second one is, $b+1=\lfloor t^{1/2}/2\rfloor\ge t^{1/2}/4$. So $b+1\ge0.96\min(\ln A,t^{1/2}/4)$, and $0.96^{1/2}/30\ge1/31$.
\end{proof}

\begin{corollary}[order of the maximum]\label{order}
Let $S_M(t)$ be the supremum of $S(t)$ over all synapses with $M$ states and all $p$. Let $\varepsilon>0$, $t\ge\max(16,60^{2/\varepsilon})$ and $M\ge t^{1/2+\varepsilon}$. Then
\[
\frac1{31}\left(\frac{\min\bigl(\frac\varepsilon{1+2\varepsilon}\ln M,\,\frac{t^{1/2}}4\bigr)}t\right)^{1/2}\le S_M(t)\le\min\Bigl(\Bigl(\frac{2\ln M}t\Bigr)^{1/2},\,\bigl(e^{-2t}I_0(2t)\bigr)^{1/2}\Bigr).
\]
So for every fixed $\varepsilon>0$, $S_M(t)$ is $\min((\ln M/t)^{1/2},t^{-1/4})$ up to constant factors that depend only on $\varepsilon$. For $t\ge1$ and all $M\ge2\lceil(32t)^{1/2}\rceil$, $S_M(t)$ lies between $c\,t^{-1/2}$ and $(2\ln M/t)^{1/2}$, with an absolute constant $c>0$.
\end{corollary}

\begin{proof}
The upper bounds are Theorems~\ref{all} and~\ref{states}, and the last lower bound is Theorem~\ref{walk}. From $M\ge t^{1/2+\varepsilon}$ we get $\frac12\ln t\le\ln M/(1+2\varepsilon)$, so
\[
\ln\frac M{60t^{1/2}}\ge\frac{2\varepsilon}{1+2\varepsilon}\ln M-\ln60 .
\]
Since $\ln M\ge\frac{1+2\varepsilon}2\ln t\ge\frac{1+2\varepsilon}\varepsilon\ln60$, this is at least $\frac\varepsilon{1+2\varepsilon}\ln M$, and it is also at least $\ln60>\frac32\ln2$. So Theorem~\ref{queue} applies.
\end{proof}

When $M$ is $t^{1/2+o(1)}$ and at least $2\lceil(32t)^{1/2}\rceil$, the bounds of Corollary~\ref{order} leave a factor of at most order $(\ln M)^{1/2}$. For times beyond order $M^2$ only the upper bounds apply.

\section{Formal proofs}

A part of the results is proved in Lean~4 with Mathlib, with the standard axioms only~\cite{REPO}. The Lean files treat a synapse with a finite set of states, weights in $[-1,1]$ and any stationary distribution, and define $S(t)$ with the matrix exponential for $r=1$. They contain
\begin{itemize}
\item the formula $S(t)=\sum_kc_ka_k$;
\item the bounds $S(t)\le e^{-t}$ for $p=1/2$ and $t\le\ln2$, and for every $p$ and $t\le\ln(27/16)$;
\item the synapse with two states and $S(t)=e^{-t}$, and the synapse with three states of Theorem~\ref{any};
\item the bound $a_k^2\le2\ln M/(k+1)$, Theorem~\ref{states}, and part (b) of Corollary~\ref{life}.
\end{itemize}
The proof of Theorem~\ref{states} in Lean uses an exponential moment bound for the signs in place of mutual information. Not formalized are Theorem~\ref{sup}, the last statement of Theorem~\ref{early}, the synapses with $M>2$ states that reach the bound there, Theorem~\ref{all}, Corollary~\ref{compare}, part (a) of Corollary~\ref{life}, and the lower bounds in Theorems~\ref{walk} and~\ref{queue} and Corollary~\ref{order}. The numbers $a_k$ are defined in Lean by the matrix formula~\eqref{ak}, and their reading as covariances is not formalized.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}